\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm,top=19mm,bottom=20mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,tgheros}
\usepackage[table]{xcolor}
\usepackage{booktabs,microtype}
\usepackage{hyperref}
\pdftrailerid{}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\definecolor{ink}{HTML}{142C41}
\definecolor{accent}{HTML}{006760}
\definecolor{muted}{HTML}{476378}
\definecolor{pale}{HTML}{EDF4F5}
\definecolor{cell0}{HTML}{215387}
\definecolor{cell1}{HTML}{FF896C}
\definecolor{cell2}{HTML}{54C9B2}
\definecolor{cell3}{HTML}{794A93}
\definecolor{cell4}{HTML}{FFD158}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
  pdftitle={A Rectangle-Free Five-Colouring of the 18 \texttimes{} 31 Grid},
  pdfauthor={Jason Davies},
  pdfsubject={A five-colouring of the 18 by 31 grid with no monochromatic rectangle},
  pdfkeywords={bipartite Ramsey numbers, grid colouring, four-cycle, Klein four-group},
  pdflang=en-GB}
\newcommand{\heading}[1]{\par\vspace{4pt}{\color{accent}\sffamily\bfseries\large #1}\par}
\newcommand{\folio}[1]{%
  {\small\sffamily\color{accent}\textls[85]{#1}\hfill \thepage\,/\,3}\par
  \vspace{-6pt}\textcolor{accent}{\rule{\linewidth}{.6pt}}\par}
\newcommand{\titleline}[1]{{\sffamily\bfseries\fontsize{19}{23}\selectfont #1\par}}
\newcommand{\caplabel}[1]{{\sffamily\bfseries\color{accent}#1.}\enspace}
\title{A Rectangle-Free Five-Colouring of the 18~\texttimes~31 Grid}
\author{Jason Davies}
\date{17 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  {\sffamily\bfseries\fontsize{18.5}{23}\selectfont\@title\par}
  {\sffamily\textbf{\@author}\quad
    \small\href{mailto:jason@jasondavies.com}{jason@jasondavies.com}%
    \hfill\textcolor{muted}{\@date}\par}\vspace{2pt}}
\makeatother
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace}{\par}
\newcommand{\tile}[2]{\begingroup\setlength{\fboxsep}{0pt}%
  \colorbox{cell#1}{\makebox[#2][c]{%
    \ifnum#1=0\color{white}\else\ifnum#1=3\color{white}\else\color{ink}\fi\fi
    \rule[-\dimexpr(#2-\ht\strutbox+\dp\strutbox)/2\relax]{0pt}{#2}%
    \sffamily #1}}\endgroup}
\newcommand{\key}[2]{{\sffamily\small\bfseries\tile{#1}{15pt}}\hspace{5pt}#2 cells}
\newlength{\side}
\newcount\gridx
\newcount\gridy
\newcommand{\colgap}{%
  \ifnum\gridx<12 \ifodd\gridx 2.55pt\else .6pt\fi
  \else\ifnum\gridx=31 0pt\else
  \ifnum\numexpr(\gridx-11)/4*4+11\relax=\gridx 2.55pt\else .6pt\fi\fi\fi}
\newcommand{\rowgap}{%
  \ifnum\gridy=18 0pt\else
  \ifnum\numexpr(\gridy-2)/4*4+2\relax=\gridy 2.55pt\else .6pt\fi\fi}
\newcommand{\axisnum}[1]{\makebox[\side][c]{%
    \color{muted}\sffamily\scriptsize\number#1}}
\def\gridcell#1{\ifx#1X\let\next\relax\else
  \tile{#1}{\side}\advance\gridx by 1\hskip\colgap
  \let\next\gridcell\fi\next}
\newcommand{\gridrow}[1]{%
  \hbox{\axisnum{\gridy}\kern1.5pt\gridx=0\gridcell#1X}%
  \advance\gridy by 1\vskip\rowgap}
\newcommand{\fullgrid}{\begingroup\footnotesize
  \vbox{\offinterlineskip\hbox{\hskip\side\kern1.5pt\gridx=0
    \loop\axisnum{\gridx}\advance\gridx by 1\hskip\colgap
    \ifnum\gridx<31\repeat}\kern4pt
    \gridy=0
    \gridrow{4000022111130304343343421214242}
    \gridrow{4111133000012122424424203033434}
    \gridrow{1434302213414300042224110032311}
    \gridrow{0422431034240121134330410212300}
    \gridrow{1344302124330144200412203101123}
    \gridrow{0242431302412403411043321100023}
    \gridrow{2413041243102214033002303241401}
    \gridrow{3401204430231031422112321434001}
    \gridrow{2143041421321023340230024030114}
    \gridrow{3041204342003312214231143210140}
    \gridrow{2124310342040030332041211421234}
    \gridrow{3032410421314212132413000343042}
    \gridrow{2214310430203403203120442113412}
    \gridrow{3302410243121143221304134004230}
    \gridrow{1310243201443021301401340324322}
    \gridrow{0203124134024312001142014322433}
    \gridrow{1130243024102430113134032402243}
    \gridrow{0023124310431240120201432143324}
  }\endgroup}

\newcommand{\witness}[7]{$#1$ & #2 & #3 & #4 & #5 & #6 & #7\\}
\newenvironment{panel}{%
  \begin{minipage}[t]{.322\linewidth}\centering
  \thinmuskip=4.5mu
  \sffamily\small\setlength{\tabcolsep}{2.45pt}\renewcommand{\arraystretch}{1.10}%
  \rowcolors{2}{pale}{white}\begin{tabular}{rcccccc}
  \toprule
  $r,s$ & $\ell$ & \tile0{13pt} & \tile1{13pt} & \tile2{13pt} & \tile3{13pt} & \tile4{13pt}\\
  \midrule
}{\bottomrule\end{tabular}\end{minipage}}
\def\duo#1{\ifx#1X\let\next\relax\else
  \tile{#1}{11pt}\let\next\partner\fi\next}
\def\partner#1{\kern.5pt\tile{#1}{11pt}\kern4pt\duo}
\newcommand{\pairrow}[2]{\hbox{\makebox[34pt][r]{\color{muted}$#1$}\kern6pt%
  \duo#2X}\kern1.8pt}
\newcommand{\paircol}[1]{\makebox[22.5pt]{\color{muted}#1}\kern4pt}

\begin{document}
\color{ink}
\pdfbookmark[1]{The colouring}{grid}
\folio{BIPARTITE RAMSEY NUMBERS}
\maketitle
\begin{abstract}
We construct a five-colouring of the $18\times31$ grid with no monochromatic
rectangle and prove that 31 is the maximum width for 18 rows. Two commuting
involutions reduce the construction to 142 digits and the verification
to 45 of the 153 pairs of rows.
\end{abstract}

\vfill
\noindent\makebox[\linewidth][c]{\fullgrid\hspace*{14.3pt}}\par
\vspace{5pt}
{\sffamily\small\hspace*{16pt}\key{0}{112}\hfill\key{1}{112}\hfill%
\key{2}{112}\hfill\key{3}{112}\hfill\key{4}{110}\hspace*{16pt}\par}
\vspace{3pt}
{\small\caplabel{Figure 1}The $18\times31$ colouring. Rows and columns are
numbered from zero. Wider gaps separate the row and column orbits under
the symmetries described on page~2.\par}

\vfill
\heading{The exact width for 18 rows}
In the grid formulation of Fenner et al.~\cite{fggp}, a \emph{rectangle}
consists of the four cells where two distinct rows meet two distinct
columns. If each cell is an edge joining its row to its column, rectangles
correspond to four-cycles in a complete bipartite graph.

\textbf{Theorem.} The $18\times n$ grid admits a rectangle-free five-colouring
if and only if $n\le31$.

\emph{Upper bound.} Two rows \emph{agree} in colour $k$ at a column if both
entries are $k$. Two agreements in the same colour between the same rows
form a monochromatic rectangle. A rectangle-free grid therefore has at
most $5\binom{18}{2}=765$ agreements.

A colour that occurs $d$ times in a column contributes $\binom d2$ agreements.
For integer $d$, the inequality $(d-3)(d-4)\ge0$ gives $\binom d2\ge3d-6$.
Summing over the five colours gives at least $3\cdot18-5\cdot6=24$
agreements per column. Hence
\[
    24n\ \le\ 5\binom{18}{2}=765\ <\ 24\cdot32 .
\]
\emph{Construction.} Figure~1 attains the bound (page~2). Deleting columns
gives every smaller width.

\newpage
\pdfbookmark[1]{Construction and proof}{proof}
\folio{THE COLOURING}
\titleline{Construction and verification}
\setlength{\parskip}{4pt}
In each group of four rows or columns in Figure~1, label the positions
$00,01,10,11$ in order. The involution $H$ flips the first bit and $A$
the second. On rows 0 and 1, $H$ fixes both and $A$ swaps them.
On columns 0 to 10, $H$ acts by $(1\;2)(7\;8)(9\;10)$ and $A$ by
$(3\;4)(5\;6)(7\;8)(9\;10)$. Only $A$ changes colours, by $(0\;1)(2\;3)$.

Table~1 gives rows 2, 6, 10 and 14 in full. In row~0, which $H$ fixes,
we need only the first column of each $H$-orbit. Apply $H$, $A$ and $HA$
to the seed cells to fill the grid.
\begin{center}\small
\renewcommand{\arraystretch}{1.06}\setlength{\tabcolsep}{6.8pt}%
\rowcolors{2}{pale}{white}
\begin{tabular}{rccccccccccc}
\toprule
Row & 0 & 1 & 3 & 5 & 7 & 9 & 11 & 15 & 19 & 23 & 27\\
\midrule
0 & 4 & 0 & 00 & 22 & 1 & 1 & 30 & 43 & 34 & 21 & 42\\
2 & 1 & 43 & 43 & 02 & 21 & 34 & 1430 & 0042 & 2241 & 1003 & 2311\\
6 & 2 & 41 & 30 & 41 & 24 & 31 & 0221 & 4033 & 0023 & 0324 & 1401\\
10 & 2 & 12 & 43 & 10 & 34 & 20 & 4003 & 0332 & 0412 & 1142 & 1234\\
14 & 1 & 31 & 02 & 43 & 20 & 14 & 4302 & 1301 & 4013 & 4032 & 4322\\
\bottomrule
\end{tabular}
\end{center}
{\small\caplabel{Table 1}The $18+4\cdot31=142$ seed digits, grouped by starting column.\par}

\heading{Counting agreements in two ways}
First count the distinct colours in which each pair of rows agrees.
Since $H$ and $A$ permute columns and colours, this count is constant
on each of the 45 orbits of unordered row pairs.

The pair $(0,1)$ is fixed. Within each group of four rows, the six pairs
form three orbits of size two, according to which bits differ. Pairs from
different groups form orbits of size four, eight involving rows 0 and 1
and $4\binom42=24$ between groups of four.

\vspace{3pt}
\begin{panel}
\witness{0,1}{1}{--}{--}{--}{--}{0}
\witness{0,2}{4}{14}{8}{6}{13}{17}
\witness{0,3}{4}{12}{26}{25}{19}{22}
\witness{0,6}{4}{4}{10}{25}{18}{15}
\witness{0,7}{4}{2}{24}{23}{11}{27}
\witness{0,10}{4}{12}{24}{28}{16}{20}
\witness{0,11}{4}{1}{9}{30}{21}{29}
\witness{0,14}{4}{3}{9}{30}{16}{27}
\witness{0,15}{4}{2}{7}{5}{13}{20}
\witness{2,3}{2}{24}{23}{27}{28}{1}
\witness{2,4}{2}{5}{0}{6}{4}{3}
\witness{2,5}{2}{14}{11}{--}{--}{10}
\witness{2,6}{4}{16}{30}{7}{9}{1}
\witness{2,7}{4}{5}{30}{18}{26}{1}
\witness{2,8}{4}{25}{29}{19}{26}{17}
\end{panel}\hfill%
\begin{panel}
\witness{2,9}{4}{5}{22}{19}{13}{--}
\witness{2,10}{4}{15}{23}{18}{4}{3}
\witness{2,11}{4}{24}{11}{18}{2}{12}
\witness{2,12}{4}{14}{29}{20}{4}{3}
\witness{2,13}{4}{25}{22}{7}{9}{21}
\witness{2,14}{4}{24}{0}{7}{28}{10}
\witness{2,15}{4}{16}{23}{27}{13}{12}
\witness{2,16}{4}{15}{0}{27}{2}{21}
\witness{2,17}{4}{15}{8}{19}{28}{10}
\witness{6,7}{2}{29}{30}{21}{22}{1}
\witness{6,8}{2}{4}{6}{0}{3}{5}
\witness{6,9}{2}{11}{14}{25}{24}{8}
\witness{6,10}{4}{19}{27}{0}{17}{8}
\witness{6,11}{4}{23}{14}{13}{17}{26}
\witness{6,12}{4}{11}{2}{0}{18}{28}
\end{panel}\hfill%
\begin{panel}
\witness{6,13}{4}{20}{10}{7}{9}{8}
\witness{6,14}{4}{20}{2}{7}{22}{5}
\witness{6,15}{4}{16}{14}{21}{3}{28}
\witness{6,16}{4}{11}{10}{12}{18}{5}
\witness{6,17}{4}{20}{--}{13}{3}{26}
\witness{10,11}{2}{6}{5}{18}{17}{--}
\witness{10,12}{2}{6}{5}{0}{4}{3}
\witness{10,13}{2}{6}{5}{28}{29}{8}
\witness{10,14}{4}{13}{21}{26}{16}{11}
\witness{10,15}{4}{10}{23}{26}{29}{20}
\witness{10,16}{4}{15}{1}{28}{14}{25}
\witness{10,17}{4}{15}{21}{2}{7}{30}
\witness{14,15}{2}{17}{18}{26}{25}{--}
\witness{14,16}{2}{3}{0}{4}{6}{5}
\witness{14,17}{2}{20}{21}{29}{28}{10}
\end{panel}\par
\vspace{3pt}
{\small\caplabel{Table 2}Each row represents an orbit of size $\ell$.
A number under colour $k$ names a column where rows $r$ and $s$ agree
in $k$. A dash makes no claim. For example, rows 2 and 5 agree
at columns 14, 11 and 10 in colours 0, 1 and 4 respectively.\par}

The ten dashes, weighted by orbit size, total $4\cdot1+4\cdot2+2\cdot4=20$.
Thus Table~2 certifies at least $765-20=745$ distinct combinations of a
row pair and a colour.

Now count by column, including repetitions. The colour classes have sizes
$4,4,4,4,2$ in column~0 and $3,3,4,4,4$ in some order in every other column.
This gives exactly $25+30\cdot24=745$ agreements. All 745 must therefore
be distinct, so there is no monochromatic rectangle.\hfill$\square$

\newpage
\pdfbookmark[1]{How the colouring was found}{search}
\folio{THE SEARCH}
\titleline{How the colouring was found}
A \emph{mask} lists the rows occupied by one colour in each column.
In both templates in \texttt{search18.cpp}, any two lists share at most
one row. Thus each mask remains rectangle-free under any permutation
of rows and columns.

We used the 110-cell mask $E$, invariant under both symmetries, for
colour~4. For colours 0 and 2 we sought two $H$-invariant placements of
the 112-cell mask $T$. Their images under $A$ give colours 1 and 3.
Together the five masks must cover each cell exactly once.

\heading{Choose the two colours in each block}
Under $H$ there are two fixed rows, five fixed columns, eight moving row
pairs and thirteen moving column pairs. Where moving pairs cross, $H$
swaps opposite corners of a $2\times2$ block and preserves their colours.
Each diagonal is therefore monochromatic. The two diagonals must differ
in colour to avoid a monochromatic rectangle.

\vspace{3pt}\noindent\makebox[\linewidth][c]{\sffamily\footnotesize
\vbox{\offinterlineskip
\hbox{\kern40pt\paircol{1}\paircol{7}\paircol{9}\paircol{11}\paircol{12}%
\paircol{15}\paircol{16}\paircol{19}\paircol{20}\paircol{23}\paircol{24}%
\paircol{27}\paircol{28}}\kern4pt
\pairrow{2,4}{43213413400402242110032131}
\pairrow{3,5}{42034241021314303412012030}
\pairrow{6,8}{41243102214303020302341041}
\pairrow{7,9}{40430230131242121324134001}
\pairrow{10,12}{12342040030332014214121324}
\pairrow{11,13}{03421312412312431003043402}
\pairrow{14,16}{31201440321031410343024232}
\pairrow{15,17}{20134023412001124013422343}}}\par\vspace{2pt}
{\small\caplabel{Figure 2}Each pair of digits gives one column of a block,
in the row order shown. Reversing the digits gives the other column.
For example, rows 2 and 4 read 43 in column 1 and 34 in column 2.\par}

For each copy of $T$ we first assigned the row pairs and fixed columns
to their counterparts in the grid. We kept only layouts in which the
five masks covered the fixed columns exactly once.

In either column of a moving pair, count the cells of one mask in each
fixed row and each moving row pair. These ten counts are independent of
the order within each pair. Across the five masks they must sum to one
per fixed row and two per row pair. An exact cover meets these totals
and uses all thirteen column pairs once per copy of $T$.

\heading{Choose the diagonals}
Each cover determines the two colours in every block. One bit sets the
order within each row or column pair in a copy of $T$. Reversing a pair
switches diagonals in every affected block. Requiring opposite diagonals
for the two colours gives one linear equation modulo two per block,
hence $8\cdot13=104$ equations in $2(8+13)=42$ variables.

Across 2,400,256 layouts the search found 1,506 exact covers. Only one
gave a consistent system. Its rank was 40. The two free bits let us apply
$H$ independently to either copy without changing its mask. These counts
apply only to the chosen templates and search conventions.

\vfill
{\small\textbf{Independent verification.} Lean~4 checks all 765 combinations
of a row pair and a colour and proves the upper bound. The repository
\texttt{rectangle-free-18x31} contains the grid, Lean proof, verifier and search.
OpenAI Codex assisted with the search, formalisation and writing.\par}
\begingroup\small\raggedright
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{4pt}{2pt}%
  {\sffamily\bfseries\large\color{accent}}}
\makeatother

\endgroup
\end{document}